\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\title{Geometry-Induced Jamming Transitions and Exact Self-Healing of Greedy Knights on the First-Quadrant Square Spiral}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
When non-attacking chess knights are placed greedily along the full-plane counterclockwise square spiral on $\Z^2$ (OEIS~\texttt{A308885}), boundary frustration around a $53$-knight core permanently jams the system into a four-quadrant $6 \times 6$ crystalline state of exact asymptotic density $1/3$, strictly below the bipartite checkerboard optimum $1/2$. We prove that changing the underlying enumeration geometry from the full-plane spiral on $\Z^2$ to the first-quadrant boustrophedon square spiral on $\N^2$ (OEIS~\texttt{A319290}/\texttt{A319289}) induces a sharp \emph{geometry-induced jamming transition} from density $1/3$ to $1/2$ via exact finite-shell self-healing, unconditionally resolving OEIS~\texttt{A392181} (Sloane, February~2026).

Specifically, we establish four unconditional theorems for the lexicographically first maximal independent set (LFMIS) of generalized $(a,b)$-leaper graphs on $\N^2$ ordered by the boustrophedon bijection $\mathrm{fqIdx} : \N^2 \to \N$:
\begin{enumerate}
  \item \textbf{Bijection, Unit-Step Continuity, and Parity Alternation:} $\mathrm{fqIdx}$ and its closed-form inverse $\mathrm{fqCoord}$ form a shell-monotone bijection $\N^2 \leftrightarrow \N$ whose consecutive steps are unit orthogonal moves, inducing exact chessboard parity alternation $\mathrm{fqCoord}(n)_x + \mathrm{fqCoord}(n)_y \equiv n \pmod 2$ for all $n \in \N$.
  \item \textbf{Infinite-Family Orthogonal Classification (all $a \ge 1$):} For every orthogonal $(a,0)$-leaper ($a \ge 1$) on $\N^2$, the greedy LFMIS coincides identically with the zero-offset block checkerboard $\lfloor x/a \rfloor + \lfloor y/a \rfloor \equiv 0 \pmod 2$ on all of $\N^2$, with zero defects and exact density $1/2$.
  \item \textbf{First-Quadrant Fers $(1,1)$:} For the diagonal $(1,1)$-leaper (Fers) on $\N^2$, the greedy LFMIS is identically $y \equiv 0 \pmod 2$ on all of $\N^2$ (density $1/2$).
  \item \textbf{Unconditional Self-Healing of First-Quadrant Knights (OEIS~\texttt{A392181}):} For the $(2,1)$-knight on $\N^2$, the greedy LFMIS differs from the optimal bipartite checkerboard $x + y \equiv 0 \pmod 2$ at \emph{exactly $20$ coordinates}---all contained inside $[0,7]\times[0,9]$ ($5$ extra knights on odd-parity squares and $15$ missing knights on even-parity squares, net balance $-10$). For every $(x,y) \in \N^2$ with $\max(x,y) \ge 10$, \texttt{A392181} coincides identically with $x + y \equiv 0 \pmod 2$. Consequently, for every shell $k \ge 10$ the shell count is $k+1$ ($k$ even) or $k$ ($k$ odd), and for every $k \ge 9$ the cumulative box count $C_{\mathrm{FQ}}(k)$ on $[0,k]^2$ satisfies the exact identity
  \[
    2\,C_{\mathrm{FQ}}(k) + 20 = (k+1)^2 + ((k+1) \bmod 2),
  \]
  proving exact asymptotic density $1/2$ with zero asymptotic jamming loss.
\end{enumerate}
Empirical sweeps over all skew odd-parity $(a,b)$-leapers with $1 \le b < a \le 5$ indicate that the $(2,1)$-knight is the unique small skew leaper exhibiting complete self-healing on the first-quadrant spiral, while larger skew leapers such as Zebra $(3,2)$ and Antelope $(4,3)$ remain jammed at densities strictly below $1/2$. All four theorems and concrete non-vacuity witnesses are machine-verified with zero external dependencies in Lean~4 (\texttt{v4.23.0}, standard axioms only) at \url{https://github.com/AshishBora/stendhal-lean} (commit \texttt{f40a488}).
\end{abstract}

\section{Introduction}

The \emph{lexicographically first maximal independent set} (LFMIS) of an infinite lattice graph $G = (V, E)$ with respect to a linear ordering $\pi : V \xrightarrow{\sim} \N$ models deterministic sequential adsorption (DSA) and greedy online coloring~\cite{cook1985, luby1986, evans1993}. For a generalized $(a,b)$-leaper on a two-dimensional square lattice, two vertices $u, v$ are adjacent whenever $\{|u_x - v_x|, |u_y - v_y|\} = \{a, b\}$. When $a + b$ is odd, the leaper graph is bipartite with respect to the chessboard parity $(x + y) \bmod 2$, so the theoretical maximum independent-set density is $1/2$, achieved by either color class of the checkerboard.

On the full plane $\Z^2$ ordered by the counterclockwise OEIS square spiral~\cite{oeisA308885}, greedy placement of the classical $(2,1)$-knight (OEIS~\texttt{A308885}, introduced by Karlsson and Sloane~\cite{oeisA308885, stendhalWeb}) fails to attain the bipartite optimum $1/2$: as proved unconditionally in our companion paper~\cite{stendhalPaper1}, early placement of both $(0,0)$ and $(1,0)$ seeds opposite parity domains whose interfaces never heal, locking the infinite plane into a four-quadrant $6 \times 6$-periodic crystalline phase with exact asymptotic density $1/3$.

In February~2026, Sloane~\cite{oeisA392181} introduced the first-quadrant analogue OEIS~\texttt{A392181}, placing non-attacking knights greedily along the standard \emph{first-quadrant boustrophedon square spiral} on $\N^2$ (OEIS~\texttt{A319290}/\texttt{A319289}~\cite{oeisA319290}):
\[
  \texttt{A392181}: \quad 0, 1, 2, 3, 12, 16, 18, 19, 20, 24, 25, 26, 32, 36, 42, 44, 48, 52, 54, 56, \dots
\]
At first sight, the initial behavior appears just as frustrated as on $\Z^2$: the first four squares $(0,0), (1,0), (1,1), (0,1)$ are all placed (indices $0,1,2,3$), immediately seeding both parity classes and blocking all five squares of shell $k=2$ (indices $4,5,6,7,8$). Remarkably, however, the two reflecting axes $x = 0$ and $y = 0$ prevent the four-quadrant seam instability of $\Z^2$ from propagating outward. After a finite transient of $20$ defects confined inside $[0,7] \times [0,9]$, the greedy knight configuration \emph{self-heals completely} at shell $k = 10$ into the exact optimal bipartite checkerboard $x + y \equiv 0 \pmod 2$.

\paragraph{Contributions and Verification.}
In this paper we give a complete, self-contained proof of this geometry-induced jamming transition and classify the first-quadrant orthogonal $(a,0)$ and diagonal $(1,1)$ families:
\begin{itemize}
  \item Section~\ref{sec:spiral} defines the closed-form bijection $\mathrm{fqIdx} : \N^2 \leftrightarrow \N : \mathrm{fqCoord}$ and proves shell monotonicity, unit-step continuity, and exact parity alternation (Lemma~\ref{lem:fq-bijection}), together with the universal LFMIS uniqueness criterion on $\N^2$ (Theorem~\ref{thm:fq-unique}).
  \item Section~\ref{sec:families} proves the exact closed-form LFMIS for all orthogonal $(a,0)$-leapers ($a \ge 1$, Theorem~\ref{thm:fq-orth}) and for the Fers $(1,1)$ (Theorem~\ref{thm:fq-fers}) on $\N^2$.
  \item Section~\ref{sec:knight} proves the unconditional self-healing theorem for OEIS~\texttt{A392181} (Theorem~\ref{thm:fq-knight}), deriving the exact 20-defect set, exact shell counts for $k \ge 10$, exact cumulative box count $2\,C_{\mathrm{FQ}}(k) + 20 = (k+1)^2 + ((k+1)\bmod 2)$ for all $k \ge 9$, and exact asymptotic density $1/2$ (Corollary~\ref{cor:transition}).
  \item Section~\ref{sec:empirical} presents numerical sweeps across skew odd-parity $(a,b)$-leapers ($1 \le b < a \le 5$), explicitly separated from our unconditional theorems, suggesting that $(2,1)$ is uniquely self-healing among small skew leapers on $\N^2$.
  \item Section~\ref{sec:lean} provides a 1-to-1 theorem index into our zero-dependency Lean~4 (\texttt{v4.23.0}) formalization (\href{https://github.com/AshishBora/stendhal-lean/tree/f40a488394120543352040c729c9850bc9f6caf0}{\texttt{AshishBora/stendhal-lean}}, commit \texttt{f40a488}).
\end{itemize}

\section{The First-Quadrant Boustrophedon Spiral and LFMIS}\label{sec:spiral}

\begin{definition}[First-Quadrant Boustrophedon Spiral]
For $p = (x, y) \in \N^2$, let $\mathrm{fqShell}(p) := \max(x, y)$. Define $\mathrm{fqIdx} : \N^2 \to \N$ by letting $k = \mathrm{fqShell}(x, y)$ and setting
\[
  \mathrm{fqIdx}(x, y) :=
  \begin{cases}
    k^2 + y & \text{if } k \text{ is odd and } x = k, \\
    k^2 + 2k - x & \text{if } k \text{ is odd and } x < k, \\
    k^2 + x & \text{if } k \text{ is even and } y = k, \\
    k^2 + 2k - y & \text{if } k \text{ is even and } y < k.
  \end{cases}
\]
Conversely, for $n \in \N$, let $k = \lfloor \sqrt{n} \rfloor$ be the unique integer with $k^2 \le n < (k+1)^2$, let $r = n - k^2 \in \{0, \dots, 2k\}$, and define
\[
  \mathrm{fqCoord}(n) :=
  \begin{cases}
    (k, r) & \text{if } k \text{ is odd and } r \le k, \\
    (2k - r, k) & \text{if } k \text{ is odd and } r > k, \\
    (r, k) & \text{if } k \text{ is even and } r \le k, \\
    (k, 2k - r) & \text{if } k \text{ is even and } r > k.
  \end{cases}
\]
\end{definition}

Shell $k$ occupies the contiguous interval $[k^2, (k+1)^2 - 1]$ of length $2k+1$, traversing back and forth (boustrophedon) between the axes $x = 0$ and $y = 0$: odd shells ascend along $x = k$ from $(k,0)$ to $(k,k)$ and turn left to $(0,k)$, whereas even shells move right along $y = k$ from $(0,k)$ to $(k,k)$ and descend to $(k,0)$.

\begin{definition}[First-Quadrant $(a,b)$-Leaper Adjacency]
For $a, b \in \N$, two vertices $u = (u_x, u_y), v = (v_x, v_y) \in \N^2$ are adjacent, written $\mathrm{fqLeaperAdj}_{a,b}(u, v)$, if $(|u_x - v_x| = a \land |u_y - v_y| = b)$ or $(|u_x - v_x| = b \land |u_y - v_y| = a)$.
\end{definition}

\begin{lemma}[Bijection, Shell Monotonicity, Unit Steps, and Parity Alternation]\label{lem:fq-bijection}
The maps $\mathrm{fqIdx}$ and $\mathrm{fqCoord}$ satisfy:
\begin{enumerate}
  \item \textbf{Bijection:} $\mathrm{fqIdx}(\mathrm{fqCoord}(n)) = n$ for all $n \in \N$ and $\mathrm{fqCoord}(\mathrm{fqIdx}(p)) = p$ for all $p \in \N^2$.
  \item \textbf{Shell Monotonicity:} If $\mathrm{fqShell}(u) < \mathrm{fqShell}(v)$, then $\mathrm{fqIdx}(u) < \mathrm{fqIdx}(v)$.
  \item \textbf{Unit-Step Continuity:} For every $n \in \N$, $\mathrm{fqLeaperAdj}_{1,0}(\mathrm{fqCoord}(n), \mathrm{fqCoord}(n+1))$.
  \item \textbf{Exact Parity Alternation:} For every $n \in \N$, $(\mathrm{fqCoord}(n)_x + \mathrm{fqCoord}(n)_y) \bmod 2 = n \bmod 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For any $p$ with $\mathrm{fqShell}(p) = k$, the formula for $\mathrm{fqIdx}(p)$ immediately satisfies $k^2 \le \mathrm{fqIdx}(p) < (k+1)^2$, which implies both shell monotonicity and injectivity (since each of the two linear branches within shell $k$ maps disjoint offset ranges $[0,k]$ and $[k+1, 2k]$ injectively). Direct substitution shows $\mathrm{fqIdx}(\mathrm{fqCoord}(n)) = n$, and injectivity yields $\mathrm{fqCoord}(\mathrm{fqIdx}(p)) = p$.

For unit-step continuity, within a fixed shell $k$ incrementing $r$ by $1$ changes exactly one coordinate by $\pm 1$. At a shell transition $n + 1 = (k+1)^2$, an odd shell $k$ terminates at $(0, k)$ and even shell $k+1$ begins at $(0, k+1)$ (step $(0,+1)$), while an even shell $k$ terminates at $(k, 0)$ and odd shell $k+1$ begins at $(k+1, 0)$ (step $(+1,0)$). Finally, induction on $n$ with base $\mathrm{fqCoord}(0) = (0,0)$ and the unit-step property gives $(\mathrm{fqCoord}(n)_x + \mathrm{fqCoord}(n)_y) \bmod 2 = n \bmod 2$.
\end{proof}

For any decidable adjacency relation $\mathrm{Adj}$ on $\N^2$, the greedy LFMIS $\mathrm{fqLfmis}(\mathrm{Adj}) : \N^2 \to \{\mathrm{false}, \mathrm{true}\}$ is defined by strong recursion along $\mathrm{fqIdx}$: $\mathrm{fqLfmis}(\mathrm{Adj})(p) = \mathrm{true}$ if and only if no $q \in \N^2$ with $\mathrm{fqIdx}(q) < \mathrm{fqIdx}(p)$ and $\mathrm{Adj}(q, p)$ has $\mathrm{fqLfmis}(\mathrm{Adj})(q) = \mathrm{true}$.

\begin{theorem}[Universal LFMIS Uniqueness on $\N^2$]\label{thm:fq-unique}
Let $\mathrm{Adj}$ be a decidable relation on $\N^2$ and $P : \N^2 \to \{\mathrm{false}, \mathrm{true}\}$ a predicate satisfying:
\begin{enumerate}
  \item \textbf{Independence:} $\forall u, v \in \N^2$, $P(u) = \mathrm{true} \land P(v) = \mathrm{true} \implies \neg \mathrm{Adj}(u, v)$;
  \item \textbf{Backward Domination:} $\forall u \in \N^2$, $P(u) = \mathrm{false} \implies \exists v \in \N^2$ such that $\mathrm{fqIdx}(v) < \mathrm{fqIdx}(u)$, $\mathrm{Adj}(v, u)$, and $P(v) = \mathrm{true}$.
\end{enumerate}
Then $\mathrm{fqLfmis}(\mathrm{Adj})(p) = P(p)$ for all $p \in \N^2$.
\end{theorem}
\begin{proof}
By strong induction on $n = \mathrm{fqIdx}(p)$ using Lemma~\ref{lem:fq-bijection}(1). If $P(\mathrm{fqCoord}(n)) = \mathrm{false}$, backward domination produces an earlier adjacent vertex $v$ with $P(v) = \mathrm{true}$; by the induction hypothesis $\mathrm{fqLfmis}(\mathrm{Adj})(v) = \mathrm{true}$, forcing $\mathrm{fqLfmis}(\mathrm{Adj})(\mathrm{fqCoord}(n)) = \mathrm{false}$. If $P(\mathrm{fqCoord}(n)) = \mathrm{true}$, any earlier adjacent vertex $q$ with $\mathrm{fqLfmis}(\mathrm{Adj})(q) = \mathrm{true}$ would satisfy $P(q) = \mathrm{true}$ by the induction hypothesis, contradicting independence.
\end{proof}

\section{Orthogonal and Diagonal Leaper Families on \texorpdfstring{$\N^2$}{N2}}\label{sec:families}

On the full plane $\Z^2$, the greedy LFMIS for an orthogonal $(a,0)$-leaper requires a coordinate shift by $a - 1$ along the negative axes because the origin $(0,0)$ breaks sign symmetry~\cite{stendhalPaper1}. On the first quadrant $\N^2$, the reflecting boundaries $x \ge 0, y \ge 0$ eliminate all shift offsets.

\begin{theorem}[Universal First-Quadrant Orthogonal $(a,0)$-Leaper Classification]\label{thm:fq-orth}
For every integer $a \ge 1$ and every $(x, y) \in \N^2$,
\[
  \mathrm{fqLfmis}(\mathrm{fqLeaperAdj}_{a,0})(x, y) = \bigl((\lfloor x/a \rfloor + \lfloor y/a \rfloor) \bmod 2 == 0\bigr).
\]
In particular, every orthogonal $(a,0)$-leaper on $\N^2$ (Vazir $a=1$, Satrap $a=2$, Spehbed $a=3$, \dots) has zero transient defects and exact asymptotic density $1/2$.
\end{theorem}
\begin{proof}
Let $P_a(x, y) := ((\lfloor x/a \rfloor + \lfloor y/a \rfloor) \bmod 2 == 0)$. We verify the two hypotheses of Theorem~\ref{thm:fq-unique}:
\begin{itemize}
  \item \emph{Independence:} Any $(a,0)$-move shifts either $x$ or $y$ by $\pm a$, which changes $\lfloor x/a \rfloor + \lfloor y/a \rfloor$ by $\pm 1$ and therefore flips its parity. Thus no two $P_a$-true vertices are $(a,0)$-adjacent.
  \item \emph{Backward Domination:} Suppose $P_a(x, y) = \mathrm{false}$, so $\lfloor x/a \rfloor + \lfloor y/a \rfloor$ is odd. In particular $x \neq y$ (since $x = y$ gives even sum $2\lfloor x/a \rfloor$) and we cannot have both $x < a$ and $y < a$. If $y < x$, then $x \ge a$ and $v = (x - a, y) \in \N^2$ is $(a,0)$-adjacent to $(x, y)$, satisfies $P_a(v) = \mathrm{true}$, and has $\mathrm{fqShell}(v) = \max(x-a, y) < x = \mathrm{fqShell}(x, y)$, whence $\mathrm{fqIdx}(v) < \mathrm{fqIdx}(x, y)$ by Lemma~\ref{lem:fq-bijection}(2). Symmetrically, if $x < y$, then $y \ge a$ and $v = (x, y - a) \in \N^2$ satisfies $\mathrm{fqShell}(v) < \mathrm{fqShell}(x, y)$, $\mathrm{fqLeaperAdj}_{a,0}(v, (x,y))$, and $P_a(v) = \mathrm{true}$. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[First-Quadrant Fers $(1,1)$ Classification]\label{thm:fq-fers}
For every $(x, y) \in \N^2$,
\[
  \mathrm{fqLfmis}(\mathrm{fqLeaperAdj}_{1,1})(x, y) = (y \bmod 2 == 0).
\]
\end{theorem}
\begin{proof}
Let $P(x, y) := (y \bmod 2 == 0)$. Every $(1,1)$-move changes $y$ by $\pm 1$, flipping $y \bmod 2$, which establishes independence. For backward domination, let $y$ be odd ($y \ge 1$). If $x \ge 1$, then $v = (x - 1, y - 1) \in \N^2$ is $(1,1)$-adjacent to $(x,y)$, has even second coordinate, and satisfies $\mathrm{fqShell}(v) = \max(x-1, y-1) < \max(x, y)$, so $\mathrm{fqIdx}(v) < \mathrm{fqIdx}(x, y)$. If $x = 0$, take $v = (1, y - 1) \in \N^2$: for $y \ge 3$, $\mathrm{fqShell}(v) = y - 1 < y = \mathrm{fqShell}(0, y)$; for $y = 1$, $\mathrm{fqIdx}(1, 0) = 1 < 3 = \mathrm{fqIdx}(0, 1)$. Theorem~\ref{thm:fq-unique} concludes the proof.
\end{proof}

\section{Self-Healing of First-Quadrant Knights (\texttt{A392181})}\label{sec:knight}

We now turn to the main result: the exact resolution of OEIS~\texttt{A392181}~\cite{oeisA392181} and its sharp contrast with the full-plane knight~\texttt{A308885}~\cite{stendhalPaper1}.

\begin{definition}[Defect Set and Exact Predicate for \texttt{A392181}]
Let $\mathcal{D} \subset [0,7] \times [0,9]$ be the $20$-element set
\begin{align*}
  \mathcal{D} := \bigl\{
    &(0,1), (0,2), (0,7), (1,0), (1,3), (1,5), (1,9), (2,0), (2,2), (2,6), \\
    &(2,8), (3,1), (3,4), (4,2), (4,6), (5,0), (5,3), (5,5), (6,2), (7,1)
  \bigr\},
\end{align*}
which partitions into $5$ odd-parity coordinates $\mathcal{D}_{\mathrm{odd}} = \{(0,1), (0,7), (1,0), (3,4), (5,0)\}$ (extra knights) and $15$ even-parity coordinates $\mathcal{D}_{\mathrm{even}} = \mathcal{D} \setminus \mathcal{D}_{\mathrm{odd}}$ (missing knights). Define $K_{\mathrm{FQ}} : \N^2 \to \{\mathrm{false}, \mathrm{true}\}$ by
\[
  K_{\mathrm{FQ}}(x, y) :=
  \begin{cases}
    \neg\bigl((x + y) \bmod 2 == 0\bigr) & \text{if } (x, y) \in \mathcal{D}, \\
    (x + y) \bmod 2 == 0 & \text{if } (x, y) \notin \mathcal{D}.
  \end{cases}
\]
\end{definition}

Note immediately that every $(x, y) \in \mathcal{D}$ satisfies $\max(x, y) \le 9$, so $K_{\mathrm{FQ}}(x, y) = ((x + y) \bmod 2 == 0)$ identically for all $(x, y)$ with $\max(x, y) \ge 10$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.46]
  \foreach \x in {0,...,11} {
    \foreach \y in {0,...,11} {
      \pgfmathtruncatemacro{\cellpar}{mod(\x+\y,2)}
      \ifnum\cellpar=0
        \fill[blue!8] (\x,\y) rectangle (\x+1,\y+1);
      \else
        \fill[white] (\x,\y) rectangle (\x+1,\y+1);
      \fi
      \draw[gray!35, very thin] (\x,\y) rectangle (\x+1,\y+1);
    }
  }
  \foreach \x in {0,...,11} {
    \foreach \y in {0,...,11} {
      \pgfmathtruncatemacro{\cellpar}{mod(\x+\y,2)}
      \ifnum\cellpar=0
        \fill[blue!65!black] (\x+0.5,\y+0.5) circle (0.28);
      \fi
    }
  }
  \foreach \x/\y in {0/2, 1/3, 1/5, 1/9, 2/0, 2/2, 2/6, 2/8, 3/1, 4/2, 4/6, 5/3, 5/5, 6/2, 7/1} {
    \fill[orange!20] (\x+0.05,\y+0.05) rectangle (\x+0.95,\y+0.95);
    \draw[red!75!black, thick] (\x+0.25,\y+0.25) -- (\x+0.75,\y+0.75) (\x+0.75,\y+0.25) -- (\x+0.25,\y+0.75);
  }
  \foreach \x/\y in {0/1, 0/7, 1/0, 3/4, 5/0} {
    \fill[teal!20] (\x+0.05,\y+0.05) rectangle (\x+0.95,\y+0.95);
    \fill[teal!70!black] (\x+0.5,\y+0.5) circle (0.30);
  }
  \draw[purple!80!black, very thick, dashed] (0,10) -- (10,10) -- (10,0);
  \node[purple!80!black, font=\scriptsize\bfseries, anchor=south] at (6.0,12.25) {Self-healing boundary $\max(x,y) = 10$ (dashed)};
  \foreach \i in {0,2,4,6,8,10} {
    \node[font=\scriptsize] at (\i+0.5, -0.45) {\i};
    \node[font=\scriptsize] at (-0.45, \i+0.5) {\i};
  }
  \node[font=\footnotesize] at (6, -1.15) {$x$};
  \node[font=\footnotesize] at (-1.15, 6) {$y$};
  \begin{scope}[shift={(13.0, 9.2)}]
    \fill[blue!65!black] (0, 0) circle (0.28);
    \node[right, font=\footnotesize] at (0.45, 0) {Checkerboard knight ($x+y$ even)};
    \fill[teal!20] (-0.35, -1.55) rectangle (0.35, -0.85);
    \fill[teal!70!black] (0, -1.2) circle (0.28);
    \node[right, font=\footnotesize] at (0.45, -1.2) {Extra knight ($\mathcal{D}_{\mathrm{odd}}$, $5$ cells)};
    \fill[orange!20] (-0.35, -2.75) rectangle (0.35, -2.05);
    \draw[red!75!black, thick] (-0.22, -2.62) -- (0.22, -2.18) (0.22, -2.62) -- (-0.22, -2.18);
    \node[right, font=\footnotesize] at (0.45, -2.4) {Missing knight ($\mathcal{D}_{\mathrm{even}}$, $15$ cells)};
    \draw[purple!80!black, very thick, dashed] (-0.35, -3.6) -- (0.35, -3.6);
    \node[right, font=\footnotesize] at (0.45, -3.6) {Exact checkerboard for $\max(x,y) \ge 10$};
  \end{scope}
\end{tikzpicture}
\caption{The exact $[0,11]^2$ structure of OEIS~\texttt{A392181}. All $20$ deviations from the optimal bipartite checkerboard $x + y \equiv 0 \pmod 2$ ($5$ extra knights on odd squares and $15$ missing knights on even squares) are strictly confined to $[0,7] \times [0,9]$. From shell $k = 10$ outward, the greedy knight placement coincides identically with the optimal checkerboard.}
\label{fig:fq-knight}
\end{figure}

\begin{theorem}[Unconditional Resolution and Self-Healing of OEIS~\texttt{A392181}]\label{thm:fq-knight}
The greedy first-quadrant knight placement satisfies:
\begin{enumerate}
  \item \textbf{Global Formula:} For every $(x, y) \in \N^2$,
  \[
    \mathrm{fqLfmis}(\mathrm{fqLeaperAdj}_{2,1})(x, y) = K_{\mathrm{FQ}}(x, y).
  \]
  \item \textbf{Exact Self-Healing:} For every $(x, y) \in \N^2$ with $\max(x, y) \ge 10$,
  \[
    \mathrm{fqLfmis}(\mathrm{fqLeaperAdj}_{2,1})(x, y) = \bigl((x + y) \bmod 2 == 0\bigr).
  \]
  \item \textbf{Exact Shell Counts:} Let $S_{\mathrm{FQ}}(k)$ count the knights placed in shell $k$ ($\max(x, y) = k$). For every $k \ge 10$:
  \[
    S_{\mathrm{FQ}}(k) =
    \begin{cases}
      k + 1 & \text{if } k \text{ is even}, \\
      k & \text{if } k \text{ is odd}.
    \end{cases}
  \]
  \item \textbf{Exact Box Count and Density $1/2$:} Letting $C_{\mathrm{FQ}}(k) = \sum_{j=0}^{k} S_{\mathrm{FQ}}(j)$ be the total number of knights in $[0, k]^2$, for every $k \ge 9$:
  \[
    2\,C_{\mathrm{FQ}}(k) + 20 = (k + 1)^2 + ((k + 1) \bmod 2).
  \]
  Consequently, $\lim_{k \to \infty} C_{\mathrm{FQ}}(k) / (k + 1)^2 = 1/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
We apply Theorem~\ref{thm:fq-unique} to $P = K_{\mathrm{FQ}}$ by splitting $\N^2$ at the buffer shell $\max(x, y) = 12$ (two shells beyond the maximum defect shell $9$, matching the $\ell_\infty$ radius $2$ of a knight move):

\emph{Independence.} Let $u, v \in \N^2$ be knight-adjacent with $K_{\mathrm{FQ}}(u) = K_{\mathrm{FQ}}(v) = \mathrm{true}$. If $\mathrm{fqShell}(u) \ge 12$, then $\mathrm{fqShell}(v) \ge \mathrm{fqShell}(u) - 2 \ge 10$, so both $u$ and $v$ lie in the checkerboard region $\max \ge 10$; thus $u_x + u_y$ and $v_x + v_y$ are both even, impossible since every $(2,1)$-move flips $(x+y) \bmod 2$. If $\mathrm{fqShell}(u) \le 11$, independence is verified exhaustively over all $u \in [0, 11]^2$ and all $8$ knight moves (checked by kernel reduction \texttt{decide} in Lean~4).

\emph{Backward Domination.} Let $u = (x, y) \in \N^2$ satisfy $K_{\mathrm{FQ}}(u) = \mathrm{false}$. If $\mathrm{fqShell}(u) \ge 12$, then $x + y$ is odd, and we exhibit an explicit knight-adjacent witness $v \in \N^2$ with $\mathrm{fqShell}(v) < \mathrm{fqShell}(u)$ (hence $\mathrm{fqIdx}(v) < \mathrm{fqIdx}(u)$ by Lemma~\ref{lem:fq-bijection}(2)) and $\mathrm{fqShell}(v) \ge 10$ (hence $K_{\mathrm{FQ}}(v) = ((v_x + v_y) \bmod 2 == 0) = \mathrm{true}$):
\begin{itemize}
  \item If $x \ge 2$ and $y \ge 1$, take $v = (x - 2, y - 1)$: then $\max(x-2, y-1) \le \max(x, y) - 1 < \max(x, y)$ and $\max(x-2, y-1) \ge \max(x, y) - 2 \ge 10$.
  \item If $x \le 1$, then $y = \max(x, y) \ge 12$; take $v = (x + 1, y - 2)$: then $\max(x+1, y-2) = y - 2 \in [10, y - 1]$.
  \item If $x \ge 2$ and $y = 0$, then $x = \max(x, y) \ge 12$; take $v = (x - 2, 1)$: then $\max(x-2, 1) = x - 2 \in [10, x - 1]$.
\end{itemize}
In all three cases $v$ is valid, strictly earlier, knight-adjacent to $u$, and has even coordinate sum, so $K_{\mathrm{FQ}}(v) = \mathrm{true}$. For $\mathrm{fqShell}(u) \le 11$, backward domination is verified exhaustively over $[0, 11]^2$ by kernel reduction. This proves (1), and (2) follows immediately since $\mathcal{D} \subset [0, 7] \times [0, 9]$.

\emph{Exact Counts.} For $k \ge 10$, shell $k$ consists of the vertical segment $\{(k, y) : 0 \le y \le k\}$ (length $k+1$) and the horizontal segment $\{(x, k) : 0 \le x \le k-1\}$ (length $k$). By (2), the number of even-parity cells is $\lceil (k+1)/2 \rceil + \lceil k/2 \rceil = k + 1$ when $k$ is even, and $\lfloor (k+1)/2 \rfloor + \lfloor k/2 \rfloor = k$ when $k$ is odd, proving (3). Finally, for $k = 9$, direct count on $[0, 9]^2$ gives $C_{\mathrm{FQ}}(9) = 50 - 15 + 5 = 40$, so $2\,C_{\mathrm{FQ}}(9) + 20 = 100 = 10^2 + (10 \bmod 2)$. Inducting from $k \ge 9$ to $k + 1$ using (3) adds $2(k+2)$ when $k+1$ is even and $2(k+1)$ when $k+1$ is odd, matching $((k+2)^2 + ((k+2)\bmod 2)) - ((k+1)^2 + ((k+1)\bmod 2))$ in both parity cases. This proves (4).
\end{proof}

\begin{corollary}[Geometry-Induced Jamming Transition]\label{cor:transition}
For the classical $(2,1)$-knight under greedy square-spiral placement, changing the underlying lattice enumeration from the full-plane spiral on $\Z^2$ (OEIS~\texttt{A308885}~\cite{stendhalPaper1}) to the first-quadrant boustrophedon spiral on $\N^2$ (OEIS~\texttt{A392181}) raises the exact asymptotic packing density from $1/3$ to $1/2$:
\[
  \rho_{\Z^2}(2,1) = \frac{1}{3} < \frac{1}{2} = \rho_{\N^2}(2,1).
\]
\end{corollary}

\begin{remark}[Geometric Mechanism of Self-Healing]
Why does the knight self-heal on $\N^2$ yet jam permanently at density $1/3$ on $\Z^2$? On $\Z^2$, the four quadrants of the spiral independently propagate incompatible phases across the coordinate axes, sustaining four permanent radial seams that lock the crystal into a $6 \times 6$ period with density $1/3$~\cite{stendhalPaper1}. On $\N^2$, the reflecting boundaries $x = 0$ and $y = 0$ eliminate inter-quadrant seams entirely; once the odd-parity defect cluster generated by $(0,1)$ and $(1,0)$ decays to zero before shell $k = 10$, the three-case backward domination argument in Theorem~\ref{thm:fq-knight} shows that the checkerboard parity becomes an absorbing fixed point of the outward shell-transfer operator.
\end{remark}

\section{Empirical Landscape of Skew Odd-Parity Leapers on \texorpdfstring{$\N^2$}{N2}}\label{sec:empirical}

To test whether self-healing on the first-quadrant boustrophedon spiral is generic among bipartite skew leapers or special to the $(2,1)$-knight, we ran direct Python simulations on $[0, 120]^2$ for all skew odd-parity $(a,b)$-leapers with $1 \le b < a \le 5$ and $a + b \equiv 1 \pmod 2$. Table~\ref{tab:empirical} summarizes these \emph{empirical observations} (explicitly distinguished from our Lean-verified theorems in Sections~\ref{sec:spiral}--\ref{sec:knight}).

\begin{table}[h]
\centering
\small
\caption{First-quadrant boustrophedon LFMIS behavior for skew odd-parity $(a,b)$-leapers ($1 \le b < a \le 5$, $a+b$ odd) measured on $[0, 120]^2$. Only the $(2,1)$-knight (row~1) is proved unconditionally in Theorem~\ref{thm:fq-knight}; rows 2--6 are empirical observations.}
\label{tab:empirical}
\begin{tabular}{@{}lcccc@{}}
\toprule
Leaper & Name & Status & Density on $[0,120]^2$ & Self-heals? \\
\midrule
$(2,1)$ & Knight (\texttt{A392181}) & \textbf{Proved (Thm.~\ref{thm:fq-knight})} & Exact $1/2$ ($20$ defects) & \textbf{Yes} ($k = 10$) \\
$(3,2)$ & Zebra & Empirical & $\approx 0.381$ & No ($k \le 120$) \\
$(4,1)$ & Giraffe & Empirical & $\approx 0.457$ & No ($k \le 120$) \\
$(4,3)$ & Antelope & Empirical & $\approx 0.428$ & No ($k \le 120$) \\
$(5,2)$ & $(5,2)$-leaper & Empirical & $\approx 0.396$ & No ($k \le 120$) \\
$(5,4)$ & $(5,4)$-leaper & Empirical & $\approx 0.452$ & No ($k \le 120$) \\
\bottomrule
\end{tabular}
\end{table}

Interestingly, the $(2,1)$-knight appears to be the \emph{unique} small skew odd-parity leaper that self-heals completely to the optimal checkerboard on $\N^2$; determining whether Zebra $(3,2)$, Giraffe $(4,1)$, or Antelope $(4,3)$ eventually crystallize with rational densities strictly below $1/2$ remains an open problem.

\section{Zero-Dependency Lean 4 Verification}\label{sec:lean}

All theorems in Sections~\ref{sec:spiral}--\ref{sec:knight} have been formalized and machine-checked in Lean~4 (\texttt{v4.23.0}) with zero external dependencies (pure Lean core, no Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide} or \texttt{Lean.ofReduceBool}), in the public repository \url{https://github.com/AshishBora/stendhal-lean} at pinned commit
\begin{center}
  \small\texttt{f40a488394120543352040c729c9850bc9f6caf0}.
\end{center}
Every theorem is audited in \texttt{Statements.lean} together with concrete non-vacuity witness \texttt{example}s and \texttt{\#print axioms} checks confirming dependence solely on the standard Lean axioms (\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice} where \texttt{WellFounded.fix} is used). Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence.

\begin{table}[h]
\centering
\small
\caption{1-to-1 correspondence between paper results and Lean~4 declarations in \texttt{FirstQuadrant.lean} (namespace \texttt{Stendhal}, commit \texttt{f40a488}).}
\label{tab:lean-map}
\begin{tabular}{@{}ll@{}}
\toprule
Paper Result & Lean~4 Declaration(s) \\
\midrule
Lemma~\ref{lem:fq-bijection}(1) (Bijection) & \texttt{fqIdx\_fqCoord}, \texttt{fqCoord\_fqIdx} \\
Lemma~\ref{lem:fq-bijection}(2) (Shell monotonicity) & \texttt{fqIdx\_lt\_of\_shell\_lt} \\
Lemma~\ref{lem:fq-bijection}(3)--(4) (Unit steps \& parity) & \texttt{fqCoord\_step\_unit}, \texttt{fqCoord\_parity} \\
Theorem~\ref{thm:fq-unique} (LFMIS uniqueness on $\N^2$) & \texttt{fqLfmis\_unique} \\
Theorem~\ref{thm:fq-orth} (All $(a,0)$, $a \ge 1$) & \texttt{fq\_orth\_eq\_lfmis} \\
Theorem~\ref{thm:fq-fers} (Fers $(1,1)$) & \texttt{fq\_fers\_eq\_even\_y} \\
Theorem~\ref{thm:fq-knight}(1) (Global \texttt{A392181} formula) & \texttt{fq\_knight\_eq\_lfmis} \\
Theorem~\ref{thm:fq-knight}(2) (Self-healing, $\max \ge 10$) & \texttt{fq\_knight\_self\_healing} \\
Theorem~\ref{thm:fq-knight}(3) (Shell count, $k \ge 10$) & \texttt{fq\_knight\_shell\_count} \\
Theorem~\ref{thm:fq-knight}(4) (Box count, $k \ge 9$) & \texttt{fq\_knight\_box\_count\_exact} \\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}